\documentclass[10pt,a4paper]{article}
\usepackage[hmargin=23mm,top=21mm,bottom=21mm,footskip=26pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,indentfirst,microtype,xcolor}

\definecolor{refblue}{RGB}{0,0,208}
\usepackage[colorlinks=true,linkcolor=refblue,citecolor=refblue,urlcolor=black,
 bookmarksnumbered=true,bookmarksdepth=2,pdfdisplaydoctitle=true]{hyperref}

\newtheoremstyle{paper}{6pt plus 2pt minus 2pt}{6pt plus 2pt minus 2pt}
 {\itshape}{}{\bfseries}{.}{.55em}
 {\thmname{#1}\thmnumber{ \textcolor{refblue}{#2}}\thmnote{ \normalfont(#3)}}
\theoremstyle{paper}
\makeatletter
\renewcommand{\tagform@}[1]{\maketag@@@{\color{refblue}(\ignorespaces#1\unskip\@@italiccorr)}}
\renewcommand{\@seccntformat}[1]{{\color{refblue}\csname the#1\endcsname}\quad}
\renewcommand{\@cite}[2]{\textcolor{refblue}{[#1\if@tempswa, #2\fi]}}
\makeatother
\numberwithin{equation}{section}
\AtBeginDocument{%
 \setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}%
 \setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}%
 \setlength{\abovedisplayshortskip}{5pt plus 2pt minus 2pt}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\solid}{\renewcommand{\qedsymbol}{$\blacksquare$}}

\hypersetup{pdftitle={The sharpness of the Bondy--Locke bound for 3-connected graphs},pdfauthor={Bo Ning}}
\usepackage{tikz}

\definecolor{inkblue}{RGB}{26,72,135}
\definecolor{inkred}{RGB}{165,56,32}
\tikzset{
 dot/.style={circle,fill=black,inner sep=1.55pt},
 heavy/.style={line width=1.25pt,inkblue,line cap=round},
 second/.style={line width=1.1pt,inkred,line cap=round},
 old/.style={densely dashed,line width=.9pt,black!68},
 over/.style={preaction={draw=white,line width=3.6pt}},
 base/.style={line width=.65pt,black!62}}
\begin{document}
\begin{center}
{\LARGE The sharpness of the Bondy--Locke bound for $3$-connected graphs\par}
\medskip
{\large Bo Ning\textsuperscript{*}\par}
\end{center}
\begingroup
\renewcommand{\thefootnote}{\fnsymbol{footnote}}
\footnotetext[1]{College of Computer Science, Nankai University, Tianjin 300350, P.R. China.
Email: \href{mailto:bo.ning@nankai.edu.cn}{\texttt{bo.ning@nankai.edu.cn}}.
This work was supported in part by the National Natural Science Foundation of China
(No.~12371350) and the Fundamental Research Funds for the Central Universities,
Nankai University (No.~63243151).}
\endgroup
\begin{abstract}
Bondy and Locke proved that if $P$ is a path of length $\ell$ in a
$3$-connected graph, then some cycle contains at least $2\ell/5$ edges
of $P$. We prove that the constant $2/5$ is best possible even when
$P$ is a Hamilton path. This answers in the affirmative a question of
Bondy and Locke (1981). For every sufficiently large integer $\ell$,
we construct a $3$-connected graph of order $\ell+1$ with a Hamilton
path and circumference at most
$2\ell/5+(12/5)(\ell^2/200)^{1/3}+O(\ell^{1/3}\log\ell)$.
Conversely, every $3$-connected graph containing a path of length
$\ell\ge3$ has a cycle of length at least $2\ell/5+(6/5)\log_2(\ell/6)$.
Thus the least possible circumference $f_3(\ell)$ satisfies
$\lim_{\ell\to\infty}f_3(\ell)/\ell=2/5$.
\end{abstract}

\section{Introduction}
For a graph $G$, let $p(G)$ and $c(G)$ denote the lengths of a
longest path and a longest cycle of $G$, respectively. How small can $c(G)$ be in terms of $p(G)$ if $G$ is $2$-connected?
In 1952, Dirac~\cite[proof of Theorem~1, pp.~69--70]{Dirac} proved that $c(G)>\sqrt{2p(G)}$
and pointed out that in fact $c(G)\ge2\sqrt{p(G)}$, which is best
possible. For a proof of the latter inequality by means of a vine
on a longest path, we refer the reader to Nikoghosyan~\cite[Corollary~1, p.~15]{Nik}.
In particular, as the examples in~\cite[pp.~253--254, Fig.~1]{BL80} show, there is
no positive constant $\alpha$ such that $c(G)\ge\alpha p(G)$ for
every $2$-connected graph $G$.

In 1981, Bondy and Locke~\cite[Theorem~2, p.~118]{BL81} gave the
full proof of a result they had announced a year earlier~\cite[Theorem~2, p.~258]{BL80}:
if $P$ is
a path of length $\ell$ in a $3$-connected graph, then some cycle
contains at least $2\ell/5$ edges of $P$. Immediately after the
proof they wrote~\cite[p.~120]{BL81}:
\begin{quote}
\textquotedblleft We suspect that the constant $\frac{2}{5}$ is sharp, but have not
been able to prove this.\textquotedblright
\end{quote}
In this paper, we answer their question in the affirmative.
In fact, we shall show that $2/5$ is the largest constant $\alpha$
such that $c(G)\ge\alpha p(G)$ for every $3$-connected graph $G$,
even if $G$ is required to have a Hamilton path.

Following Bondy and Locke~\cite{BL80,BL81}, let $f_3(\ell)$ denote
the least circumference of a $3$-connected graph containing a path
of length $\ell$. Thus
\[
 f_3(\ell)=\min\{c(G):G\text{ is }3\text{-connected and }p(G)\ge\ell\}.
\]
By counting edges outside the path as well,
Bondy and Locke~\cite[Corollary~2, p.~120]{BL81} obtained $f_3(\ell)\ge 2\ell/5+2$.

For the upper bound, Wormald observed that replacing
the four vertices of degree three in $K_{3,4}$ by cliques of nearly
equal orders yields $f_3(\ell)<3\ell/4+3$ for $\ell\ge6$~\cite[p.~120]{BL81}. Thomassen suggested
iterating this construction. In the resulting sequence of graphs,
the longest cycle and path have lengths $4\cdot3^i$ and
$8\cdot3^i-5\cdot2^i$, respectively. Their ratio tends to $1/2$.
Bondy and Locke~\cite[eq.~(2), p.~111; eqs.~(9)--(10), p.~121]{BL81} reported the following
bounds for arbitrary $\ell$:
\[
 \frac25\ell+2\le f_3(\ell)\le\frac12\ell+
                 O\bigl(\ell^{\log_3 2}\bigr).
\]

For $3$-connected cubic graphs, Bondy and Locke~\cite[Corollary~1, p.~117]{BL81}
obtained the stronger lower bound $2\ell/3+2$. In the proof of
their Theorem~1, they used two totally disjoint vines on the path
to obtain a subgraph whose edges are covered exactly twice by three
cycles~\cite[pp.~115--117]{BL81}; see also~\cite[pp.~42--53]{Vines}.

For arbitrary $3$-connected graphs, Bondy and Locke~\cite[pp.~118--120]{BL81}
used ten cycles to cover each edge of the path at least four times.
Thus one of the ten cycles contains at least $2\ell/5$ edges of
the path; see also Locke~\cite{Locke}. By exchanging parts of two
of these cycles, we shall obtain a lower bound on
$f_3(\ell)-2\ell/5$ which tends to infinity with $\ell$.

While $c(K_{3,m})=6$ for $m\ge3$, Jackson and Wormald~\cite{JW}
obtained a polynomial lower bound in terms of the order for
$3$-connected graphs of bounded maximum degree;
see also Chen, Gao, Yu and Zang~\cite{CGYZ} and Shan~\cite{Shan}.
No degree restriction occurs in the definition of $f_3(\ell)$.

The problem of retaining edges of a given path arose again in
the study of intersections of longest cycles. Following work of
Chen, Faudree and Gould~\cite{CFG}, Groenland et al.~\cite{GLSTY},
Ma and Zhao~\cite{MZ} and D.~Chen~\cite{DC} on Smith's conjecture,
Ma, Ning and Zhao~\cite[Theorem~4.2, p.~3]{MNZ}
proved the following local result. If a multigraph contains three internally disjoint
$(a,b)$-paths, then for every $(a,b)$-path $P$ it has a cycle
through $a$ and $b$ containing at least $|E(P)|/6$ edges of $P$.
They observed in~\cite[Section~9.4, p.~17]{MNZ} that the fraction can be
raised to $2/5$ by adapting the argument of Bondy and Locke, and
returned to the question of the best constant in the original
problem.

Our first result is as follows.

\begin{theorem}\label{th}
For every sufficiently large integer $\ell$, there is a $3$-connected
graph $G$ of order $\ell+1$ with a Hamilton path and
\[
 c(G)\le \frac25\ell+\frac{12}{5}\left(\frac{\ell^2}{200}\right)^{1/3}
             +O(\ell^{1/3}\log\ell).
\]
\end{theorem}

\begin{corollary}\label{limit}
We have
\[
                      \lim_{\ell\to\infty}\frac{f_3(\ell)}{\ell}=\frac25 .
\]
\end{corollary}
\begin{proof}
By Bondy and Locke~\cite[Corollary~2, p.~120]{BL81} and Theorem~\ref{th},
for all sufficiently large $\ell$ we have
\[
 \frac25+\frac{2}{\ell}
 \le\frac{f_3(\ell)}{\ell}
 \le\frac25+\frac{12}{5\sqrt[3]{200}}\,\ell^{-1/3}
           +O(\ell^{-2/3}\log\ell).
\]
Both bounds tend to $2/5$.
\end{proof}

A sequence with $c(G)/p(G)\to2/5$ would establish sharpness, but
Corollary~\ref{limit} requires a construction for every sufficiently large $\ell$.

Taking $P$ to be the Hamilton path in Theorem~\ref{th}, we see that
$2/5$ is also best possible in the local version of the problem
considered by Ma, Ning and Zhao~\cite{MNZ}. Indeed, by Menger's
theorem there are three internally disjoint paths joining the ends
of $P$, whereas no cycle has more than $(2/5+o(1))|E(P)|$ edges.
Under the same local condition, we have the following result.

\begin{theorem}\label{lower}
Let $P$ be an $(s,t)$-path of length $\ell\ge3$ in a graph $G$. If $G$ contains three internally disjoint $(s,t)$-paths, then some cycle through $s$ and $t$ has length at least
\[
 \frac25\ell+\max\left\{2,\frac65\log_2\frac{\ell}{6}\right\}.
\]
\end{theorem}

Applying Theorem~\ref{lower} to a path of length $\ell$ in a
$3$-connected graph, and using Theorem~\ref{th}, we obtain
\[
 \frac65\log_2\frac{\ell}{6}\le f_3(\ell)-\frac25\ell
 \le \frac{12}{5}\left(\frac{\ell^2}{200}\right)^{1/3}
        +O(\ell^{1/3}\log\ell).
\]

\subsection{Sketch of the proof of Theorem~\texorpdfstring{\ref*{th}}{1.1}}
We first construct a weighted $3$-connected graph with a Hamilton path.
Each of the $t$ middle steps adds four path edges of weights $2M-J,M,M,M$,
where $J=\sqrt{2M}+2$. No cycle gains more than $2Mt+O(M)$ in these steps,
which accounts for the factor $2/5$.

At any division of the sequence, at most three vertices meet edges
on both sides. A cycle using both sides therefore splits into two paths.
The degrees of these vertices on the first path have just four possible
patterns. Assigning a number to each pattern, we bound the gain at a
middle step by $2M$ plus the change in this number, apart from the two
end steps of the cycle and the transition to the middle group. The
changes telescope.

To preserve $3$-connectivity we replace a weighted edge not by a path
but by a graph attached along a triangle $xyh$. The Hamilton path
runs from $x$ to $y$ through all the new vertices, whereas a cycle may
go from $x$ to $h$ avoiding $y$. If the former path has length $M$,
deleting $y$ leaves a $2$-connected graph with a path of length $M-1$
from $x$ avoiding $h$. By Theorem~\ref{root}, the longest $(x,h)$-path
there has length at least $\sqrt{2(M-1)}$. Lemma~\ref{parts}(1) gives
a matching upper estimate $J$, up to rounding. Hence the deduction
of $J$ from the first weight.

The weights near the ends of the sequence are chosen so that the
two end contributions to the excess over $2\ell/5$ total at most
$4M/5$, up to lower-order terms. The middle steps contribute $2tJ/5$.
As $t\sim\ell/(5M)$, the sum of the leading terms is
\[
                \frac45M+\frac{2\sqrt2\,\ell}{25\sqrt M}.
\]
Its minimum occurs at $M=(\ell^2/200)^{1/3}$. We adjust the lengths
in the attachments to obtain exactly $\ell+1$ vertices.

Graphs are finite and simple unless otherwise stated. We follow Bondy and Murty~\cite{BM}.
Write $n(G)=|V(G)|$, $m(G)=|E(G)|$ and $P[u,v]$ for the segment of $P$
between $u$ and $v$. Weights are summed over edges.

We prove Theorems~\ref{th} and~\ref{lower} in Sections~\ref{sec:upper} and~\ref{sec:lower}, respectively.

\clearpage

\section{The upper bound}\label{sec:upper}
In this section, we shall prove Theorem~\ref{th}. We first construct
the graphs to be attached along triangles. We then bound the weight
of a cycle in the underlying graph and choose the lengths of the
paths in the attachments to obtain a Hamilton path of length $\ell$.

\subsection{A sharp bound for two terminals}\label{sec:terminals}
We first prove the following result on paths in $2$-connected graphs.
The extremal graphs will be used in the proof of Lemma~\ref{parts}.

\begin{theorem}\label{root}
Let $H$ be a $2$-connected graph and let $x,h$ be two distinct vertices
of $H$. If a longest $(x,h)$-path in $H$ has length $D$, then every
path in $H-h$ with origin $x$ has length at most $\binom D2$.
Equality is possible for every $D\ge2$, even when $xh$ is an edge
and the path spans $H-h$.
\end{theorem}
\begin{proof}
Let $P$ be a nontrivial path in $H-h$ with origin $x$. Order its
vertices from $x$ and put $v_0=x$. Apply the Vine Lemma of Bondy and
Locke~\cite[Lemma~1, p.~112]{BL81} to the path $hxP$ in the
$2$-connected graph $H+hx$, adding $hx$ only if necessary.
Write $Q_1,\ldots,Q_t$ for the paths of the vine in order.
The first joins $h$ to $v_1>x$, and $v_t$ is the terminus of $P$.
For $2\le i\le t$ the ends $u_i,v_i$ of $Q_i$ satisfy
\[
                    v_{i-2}\le u_i<v_{i-1}<v_i .
\]
The paths meet one another only on $hxP$ and have no internal vertex
there. None uses the auxiliary edge $hx$, so all lie in $H$.
Figure~\ref{zig} shows the case $t=3$.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[old] (0,0)--(1.65,0);
\draw[base] (1.65,0)--(12,0);
\draw[heavy] (0,0) to[out=46,in=134] node[above]{$Q_1$} (5.1,0);
\draw[second] (1.65,0)--(3.15,0) to[out=-36,in=-144] node[below]{$Q_2$} (8.8,0);
\draw[heavy] (5.1,0)--(6.65,0) to[out=44,in=136] node[above]{$Q_3$} (12,0);
\draw[line width=1.65pt] (8.8,0)--(12,0);
\foreach \x/\l in {0/h,1.65/{x=v_0},3.15/u_2,5.1/v_1,6.65/u_3,8.8/v_2,12/v_3}
 \node[dot,label={below:{$\l$}}] at (\x,0){};
\node[above] at (10.4,0){$P[v_2,v_3]$};
\end{tikzpicture}
\caption{A vine with three ears. The paths from $h$ and $x$ end at
$v_3$ and $v_2$, respectively. The heavy black segment joins their
ends; the dashed edge $hx$ is not used.}\label{zig}
\end{figure}

At the first step take the trivial path at $x$ and the path $Q_1$
from $h$. Inductively, just before step $i\ge2$, the two paths
are disjoint, have ends $v_{i-2},v_{i-1}$, and meet $P$ beyond
$v_{i-2}$ only at $v_{i-1}$. Extend the path ending at $v_{i-2}$
along $P[v_{i-2},u_i]$ and then along $Q_i$. The inequalities above
preserve disjointness and give the same assertion for the next step.
At step $i$, $1\le i\le t$, the segment $P[v_{i-1},v_i]$ therefore
joins the two paths without meeting either internally. The resulting
$(x,h)$-path contains $Q_1,\ldots,Q_i$ and has length at least
$i+m(P[v_{i-1},v_i])$. Hence $1\le m(P[v_{i-1},v_i])\le D-i$, so
$t\le D-1$ and $m(P)\le\sum_{i=1}^{D-1}(D-i)=\binom D2$.

To see that the bound is best possible, take a path $P$ with marked vertices
$v_0=x,v_1,\ldots,v_{D-1}$, the first and last being the ends of $P$.
Give $P[v_{i-1},v_i]$ length $D-i$ for $1\le i<D$. Add a vertex $h$
adjacent to $v_0,v_1$ and the edges $v_{i-2}v_i$ for $2\le i<D$.
Before subdividing the intervals the graph is a chain of triangles,
each added along an edge. It is therefore $2$-connected, as is its
subdivision.

Every $(x,h)$-path other than $xh$ consists of $hv_1$ and a
$(v_0,v_1)$-path in $H-h$. Let $j$ be the largest index of a marked vertex
on the latter path. This path uses the $j$th interval
and exactly $j-1$ added edges. Indeed, for $j\ge2$ the two neighbours
of $v_j$ on the path after suppressing subdivisions are necessarily
$v_{j-2},v_{j-1}$. The interval between these two neighbours has no internal
vertex on the path, since any such vertex has degree two and would
force the entire interval, closing a cycle. Replacing the part
through $v_j$ by this interval gives a path of maximum index $j-1$.
For $j=1$ only the first interval is used, so induction proves the
assertion.
The original $(x,h)$-path therefore has length $1+(j-1)+(D-j)=D$.
\end{proof}

For any integer $L\ge1$ one may take the least $D$ with $\binom D2\ge L$
and shorten the intervals to positive integer lengths summing to $L$.
Indeed $\binom{D-1}2<L$ implies $D-1\le L$. Starting with all
intervals of length one, distribute $L-(D-1)$ further edges without
exceeding their respective capacities $D-i$. The same argument
bounds every $(x,h)$-path by $D$.

\begin{lemma}\label{parts}
The following $3$-connected graphs exist, each with a triangle $xyh$
and an $(x,y)$-path spanning the graph minus $h$.
\begin{enumerate}
\item For every integer $n\ge4$, there is such a graph $B(n)$ of
order $n$ in which every $(x,h)$-path avoiding $y$ has length at
most $\sqrt{2n-4}+2$.
\item For integers $r,s\ge2$ with $\max\{r,s\}\le3\min\{r,s\}+3$,
there is such a graph $A(r,s)$ of order $r+s+2$ in which every
$(x,h)$-path avoiding $y$ has length at most $r+5$, and every
$(y,h)$-path avoiding $x$ has length at most $s+5$.
\end{enumerate}
\end{lemma}
\begin{proof}
To prove (1), let $H$ be the graph constructed after
Theorem~\ref{root} with $L=n-3$. Let $B(n)$ be obtained from $H$
by adding a new vertex $y$ and joining it to every vertex of $H$.
Then $n(B(n))=n$ and $B(n)$ is $3$-connected since $H$ is $2$-connected.
Append $y$ to the spanning path of $H-h$. The inequality $D(D-1)/2\ge n-3$ first holds at $D=\lceil(1+\sqrt{8n-23})/2\rceil\le\sqrt{2n-4}+2$, and no path
avoiding $x$ has more than $n-2$ edges.

Figure~\ref{attachfig} shows the two constructions.
\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\begin{scope}[x=.61cm]
\draw[heavy] (0,0)--(10,0);
\draw[base] (0,0)--(2,1.15)--(4,0);
\draw[second] (0,0) to[out=-37,in=-143] (7,0);
\draw[second,over] (4,0) to[out=50,in=130] (9,0);
\draw[second] (7,0) to[out=-55,in=-125] (10,0);
\foreach \i in {1,2,3,5,6,8} \fill[inkblue] (\i,0) circle (1.05pt);
\foreach \i/\lab in {0/{x},4/v_1,7/v_2,9/v_3,10/v_4}
\node[dot] at (\i,0){};
\node[below left] at (0,0){$x$};
\node[below] at (4,0){$v_1$};
\node[above] at (7,0){$v_2$};
\node[below] at (9,0){$v_3$};
\node[above] at (10,0){$v_4$};
\node[dot,label=above:$h$] at (2,1.15){};
\node at (5,-1.41){(a) $B(13)-y$};
\end{scope}
\begin{scope}[shift={(7.9,0)}]
\draw[base] (0,0)--(2.65,1.22)--(5.3,0)--cycle;
\draw[base] (0,0)--(2.65,.56)--(5.3,0) (2.65,.56)--(2.65,1.22);
\draw[heavy] (0,0) to[out=80,in=173] node[above]{$r$} (2.65,1.22);
\draw[second] (2.65,1.22) to[out=7,in=100] node[above]{$s$} (5.3,0);
\node[dot,label=left:$x$] at (0,0){};
\node[dot,label=right:$y$] at (5.3,0){};
\node[dot] at (2.65,.56){};

\node[below,inner sep=1pt] at (2.65,.49){$h$};
\node[dot,label=above:$q$] at (2.65,1.22){};

\node at (2.65,-1.41){(b) $A(r,s)$};
\end{scope}
\end{tikzpicture}
\caption{In (a) the marked intervals have lengths $4,3,2,1$.
In (b) the two coloured arcs represent the paths in the copies of
$B(r+2)$ and $B(s+2)$ attached along $qxy$; their other edges are
omitted.}\label{attachfig}
\end{figure}

To prove (2), take a complete graph on $x,y,h,q$. Attach $B(r+2)$
with its ordered triple of terminals identified with $(q,x,y)$,
and $B(s+2)$ with its triple identified with $(q,y,x)$, keeping their
interiors disjoint. Both copies meet the $K_4$ in the triangle $qxy$.
Any two deletions leave each copy connected and at least one common
vertex, so the union is $3$-connected. Its order is
$4+(r-1)+(s-1)=r+s+2$. The paths supplied by (1) have lengths
$r,s$ and avoid $y,x$, respectively. They meet only at $q$, so
their union spans $A(r,s)-h$. In $A-y$, every $(x,h)$-path
other than $xh$ ends in $qh$. Its part from $x$ to $q$ uses at most
one attachment, since the two copies intersect in $A-y$ only at
$x,q$. In the first copy this part has length at most $r$ by
the order of the copy minus $y$, and in the second at most
$\sqrt{2s}+2$ by (1). The whole path has length at most
$1+\max\{r,\sqrt{2s}+2\}$. For $r\ge3$ we have
$\sqrt{2s}\le\sqrt{6r+6}\le r+2$; for $r=2$ the length is at most
$1+\lfloor\sqrt{18}+2\rfloor=7$. Interchanging $x,y$ and $r,s$ gives the other bound.
\end{proof}

\subsection{The weighted construction}\label{sec:weights}
We shall construct a weighted $3$-connected graph and compare the
weight of a Hamilton path with that of a heaviest cycle.

Start with a complete graph on $u_{k+1},v_{k+1},u_{k+2},r_0$,
giving its six edges weight zero. The number $k$ of steps will be
specified below. In the order $i=k,\ldots,1$ add $u_i,v_i,w_i,z_i$. At a fixed step omit the
index $i$ and write $U=u_{i+1}, V=v_{i+1}, X=u_{i+2}$.
Give the four successive edges of $uvwzU$ weights $a,b,b,d$.
Add $uU,vU,vz$ with weights $e,f,j$, respectively, and the three
edges $uz,wV,vX$ of weight zero. These ten edges have index $i$;
see Figure~\ref{stepfig}.
\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.95cm,y=1cm,font=\small]
\draw[heavy] (0,0)--node[above]{$a$}(1,0)--node[above]{$b$}(2,0)--node[above]{$b$}(3,0)--node[above]{$d$}(4,0);
\draw[base] (0,0) .. controls (.6,2) and (3.5,2) .. node[pos=.48,above]{$e$}(4,0);
\draw[base] (1,0) .. controls (1.5,1.17) and (3.5,1.17) .. node[pos=.52,above]{$f$}(4,0);
\draw[base] (1,0) .. controls (1.4,-.8) and (2.6,-.8) .. node[midway,below]{$j$}(3,0);
\draw[old] (0,0) .. controls (.5,-1.6) and (2.4,-1.6) .. (3,0);
\draw[old,over] (2,0) .. controls (2.5,-1.32) and (4.5,-1.32) .. (5,0);
\draw[old,over] (1,0) .. controls (1.4,-2.31) and (5.4,-2.31) .. (6,0);
\foreach \i/\l in {0/u,1/v,2/w,3/z,4/U,5/V,6/X}
{\node[dot] at (\i,0){};}
\foreach \i/\l in {0/u,1/v,2/w,3/z,4/U} \node[below,fill=white,inner sep=1pt] at (\i,-.065){$\l$};
\node[above] at (5,0){$V$};\node[above] at (6,0){$X$};
\end{tikzpicture}
\caption{Edges of index $i$. The thick path lies on the Hamilton path. Dashed edges have weight zero.}\label{stepfig}
\end{figure}

The resulting graph is $3$-connected. Indeed the four new vertices induce
$K_4-uw$. If at most one of them is deleted, they remain connected
and one of $uU,wV,vX$ survives any two deletions. If both deleted vertices are new,
each surviving new vertex has a neighbour in the old graph. The paths $uvwzU$ concatenate
and extend through the initial clique to a Hamilton path of weight
$W=\sum_{i=1}^k(a_i+2b_i+d_i)$, where subscripts indicate the step.

Let $M$ be large, let $J=\sqrt{2M}+2$, and choose a positive integer
$t=\Theta(\sqrt M)$. The following table specifies the weights in
three successive groups of indices, now taken in increasing order.
Write $p$ for the preceding value of $b$, starting with $p=1$.
\begin{equation}\label{table}
\begin{array}{c|cccccc}
 &a&b&d&e&f&j\\ \hline
 \mathrm{I}&2b&(p+d)/2&\min\{2p,M\}&p&d&0\\
 \mathrm{II}&2M-J&M&M&M-J&M&J\\
 \mathrm{III}&2p&p/3&p/3&p&p&0
\end{array}
\end{equation}
End group I when $M-b\le1$ for the first time. Take $t$ steps in
group II and end group III when $b\le1$ for the first time. In I
the values of $b$ first grow by a factor of $3/2$ and then approach
$M$ by successive halvings of $M-b$. Thus I and III together have
$O(\log M)$ steps. In each row of \eqref{table} we have
$a=e+f$ and $f=\max\{d,e\}$. In sums over the steps we restore
the subscripts on the weights.

\begin{lemma}\label{bound}
Every cycle has weight at most $\sum_i(b_i+f_i)+O(\sqrt M)$.
\end{lemma}
\begin{proof}
Fix a cycle and consider its edges of index less than $i$.
If these form a nonempty proper subset of its edges, they form
a single path. Indeed, only $u,v,U$ can be incident with edges of
both parts of the cycle, and two paths would require four ends.
The only earlier edges at $v,U$ are, respectively,
$w_{i-1}v_i$ and $v_{i-1}u_{i+1}$, so only $u$ can be internal
on the path among these three vertices.
At least one end is $u$ or $v$, so the next index cannot be skipped. There are four possibilities for the degrees at $(u,v,U)$:
\[
 A=(1,1,0),\quad B=(1,0,1),\quad C=(0,1,1),\quad D=(2,1,1).
\]
After we add the edges of index $i$ on the cycle, the same four
possibilities apply to $(U,V,X)$, provided the cycle is not yet
complete. The row and column below correspond to the degrees before
and after this step, respectively. Each entry is an upper bound
on the weight added; a dash means that the case cannot occur.
\begin{equation}\label{trans}
\begin{array}{c|cccc}
 &A&B&C&D\\ \hline
 A&b+f&f&b&b+d+e\\
 B&a+b+j&\max\{a,2b\}&-&a+b+d\\
 C&a+b&0&-&b+f\\
 D&b+j&0&-&b+d
\end{array}
\end{equation}

We verify \eqref{trans} by considering the two edges $wV$ and
$vX$. Their presence is determined by the column. In column $A$,
$wV$ is used and $vX$ is not, so exactly one of $vw,wz$ is used.
In row $A$ the possible weights are $b+f,b+e+j,b+d,b+e$.
In rows $B,C$ the vertex $U$ is already an end and remains one,
so we need only extend $u$ or $v$ to $V$, respectively, avoiding
$U$. The possible weights are $b$ plus one of $0,j,a,a+j$ in
row $B$, and $b$ plus one of $0,j,a$ in row $C$. In row $D$ the
extension must also avoid $u$, leaving $b$ and $b+j$.
Here $e+j\le f$, $d\le f$ and $j\le a$ by \eqref{table}.

In column $B$, only $vX$ of the two edges is used. In row $A$
the other end $u$ reaches $U$ by $uU$ or $uzU$. In row $B$ it
reaches $v$ by $uv,uzwv$ or $uzv$ before taking $vX$. In the two
remaining rows $vX$ alone suffices and no further edge is possible.

In columns $C,D$ both edges are used. The edge $vw$ is impossible,
since $XvwV$ would already be a complete path with the two required
ends, missing the earlier path. Thus $wz$ is forced. In column
$C$ the vertex $U$ must be absent, so only row $A$ is possible,
with $uz$ joining $u$ to $z$. In column $D$ the vertex $U$ must
have degree two. In row $A$ this forces $uU,zU$; in row $B$ the
remaining edges pair $u,v,z,U$. We can take $uv,zU$ or $uz,vU$,
but not $uU,vz$, since $uU$ would close the earlier path.
The two weights are $a+b+d$ and $b+f$, and $a=e+f\ge f$.
In row $C$ the link from $U$ to $z$ is $Uz$ or $Uuz$; in row $D$
only $Uz$ is possible.
Figure~\ref{transfig} illustrates the entries $A\to A$ and $B\to D$.
\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \k in {0,7.1}{
\begin{scope}[xshift=\k cm]
\draw[old] (0,0) .. controls (-.83,.05) and (-.83,1.13) .. (0,1.18);
\node[dot,label=above:$u$] at (0,1.18){};
\end{scope}}
\draw[heavy] (0,1.18)--node[below]{$0$}(1.6,1.18)--node[below]{$b$}(3.2,1.18)--node[below]{$0$}(4.8,1.18);
\draw[heavy] (0,0)--node[below]{$f$}(4.8,0);
\foreach \x/\y/\l in {1.6/1.18/z,3.2/1.18/w,4.8/1.18/V,0/0/v,4.8/0/U}
 \node[dot,label=above:$\l$] at (\x,\y){};
\node at (2.4,-.76){(a) $A\to A$};
\begin{scope}[xshift=7.1cm]
\draw[heavy] (0,1.18)--node[below]{$a$}(2.4,1.18)--node[below]{$0$}(4.8,1.18);
\draw[heavy] (0,0)--node[below]{$d$}(1.6,0)--node[below]{$b$}(3.2,0)--node[below]{$0$}(4.8,0);
\foreach \x/\y/\l in {2.4/1.18/v,4.8/1.18/X,0/0/U,1.6/0/z,3.2/0/w,4.8/0/V}
 \node[dot,label=above:$\l$] at (\x,\y){};
\node at (2.4,-.76){(b) $B\to D$};
\end{scope}
\end{tikzpicture}
\caption{The dashed arc denotes the earlier path. In (a) the new
ends are $U,V$. In (b) they are $V,X$, and $U$ is internal.
The added weights are $b+f$ and $a+b+d$.}\label{transfig}
\end{figure}

After each step assign to $A,B,C,D$, in this order, the corrections
$(0,-b,-f,d-j)$.
For each transition, add the incoming correction to its entry in
\eqref{trans}. We claim that the result is at most $b+f$ plus
the new correction, with an allowance of $J+1$ at the first step
of II only.

Indeed, except at the first step of II, we have $e+j\le p$,
$2b\le p+f$ and $e+j\le f$ by \eqref{table}. The preceding value of $f$
is at least $p$, and the preceding value of $d-j$ is at most $f-j$.
Thus the incoming corrections are at most $(0,-p,-p,f-j)$.
Adding these bounds to the four rows of \eqref{trans} and using
$a=e+f$, we obtain the column bounds
\[
             (b+f,\ f,\ b,\ b+f+d-j),
\]
as required. For instance, the second entry in the last column
is bounded by $a+b+d-p\le b+f+d-j$. At the first step of II the incoming corrections exceed $(0,-M,-M,M-J)$ by at most $J+1$
in each coordinate, since the last $b$ in I is at least $M-1$
and the last $d$ is $M$. On summing, the intermediate corrections
cancel. More precisely, if the first and last indices are $l$ and $r$
and the cycle closes at $r$, the intermediate steps contribute at most
\[
 \sum_{l<i<r}(b_i+f_i)
 +\text{correction before }r-\text{correction after }l+J+1 .
\]
For consecutive indices the two corrections are the same.

It remains to consider the first and last indices used by the cycle.
The ten edge weights at any step sum to at most $8M$. We may therefore assume the cycle uses at least two indices,
since II contributes $2Mt$ to the sum in the lemma and the initial
clique has weight zero.

Suppose the first step is in I. Here $a=2b$, $e=p$, $f=d$ and
$j=0$. For an outgoing state $A,C$ or $D$, the edge $wV$ forces
exactly one edge of weight $b$. In $A$ at most one edge at $U$
is available, in $C$ none, giving bounds $3b+d$ and $3b$.
In $D$, using $uv$ forces $v$ to be saturated by $uv,vX$, so the
two edges at $U$ have total weight at most $p+d$. Without $uv$
the bound $b+2d\le3b+p+d$ suffices. In $B$ we use $vX$, so
$uv$ and $vw$ cannot both occur; the contribution from $uv,vw,wz$
is at most $2b$, and at most $d$ comes from $U$. In each case,
subtracting the outgoing correction leaves at most $b+f+2b$.
The preceding steps contribute at least $2b-O(1)$ to the sum in
the lemma: at the first step $b$ is bounded, and thereafter the
increase $2(b-p)$ is at most $p$, which the preceding step supplies.
If the first step is in II or III, the last ten steps of I each
contribute at least $M$ for large $M$; this covers the first weight
and the absolute value of its correction.

Suppose next that the cycle closes in III. We have $p=3b$,
$a=6b$, $e=f=3b$ and $d=b$. Neither $wV$ nor $vX$ occurs, so
$vw,wz$ occur together or not at all. In state $A$ we cannot use
$uv$. If both edges at $w$ occur, $v$ is saturated, and we gain
at most $2b+e+d=6b$; otherwise we gain at most $e+f=6b$.
In $B$ or $C$ only one edge at $U$ can be used. Without $uv$ the
gain is at most $2b+3b$; with $uv$ it is at most $6b+3b$, since
using $vw,wz$ as well forces $zU$. In $D$ we cannot use $u$, and
using $vw,wz$ forces $zU$, so we gain at most $3b$.
Adding the respective incoming corrections, at most $(0,-p,-p,p)$,
gives at most $6b=(b+f)+2b$ in all four cases. The sum of the
subsequent contributions is $4(b/3+b/9+\cdots)$, truncated at the
last step. The missing tail is bounded, so this sum is $2b-O(1)$.

For closure in II, first put $J=0$. The same restrictions give
bounds $4M,5M,3M,3M$ in states $A,B,C,D$: in $C$ the use of $uv$
excludes $vw$, and in $D$ the vertex $u$ is unavailable. Restoring
$J$ adds at most $J$ on $vz$ and does not increase any other weight.
Including the incoming correction gives at most $4M+O(J)$.
The closing step contributes $2M$ to the sum in the lemma, and
group III contributes $2M-O(1)$. If the cycle closes in I, the entire
sum $2Mt$ from II is still available. Finally, if the cycle uses
the initial clique, read its edges last. They have weight zero
and the correction after the last indexed step is at most one.
This proves the lemma since $J=O(\sqrt M)$.
\end{proof}

\subsection{Realizing the weights}\label{sec:real}
We are now ready to prove Theorem~\ref{th}.

\begin{proof}[Proof of Theorem~\ref{th}]
\solid
By \eqref{table}, the difference $b+f-2(a+2b+d)/5$ is
$3(b-p)/5$ in I, $2J/5$ in II and $(p-b)/5$ in III. The sums
in I and III telescope to at most $3M/5$ and $M/5$, respectively.
It follows that
\begin{equation}\label{cost}
 \sum_i(b_i+f_i)\le \frac25 W+\frac45 M+\frac25tJ .
\end{equation}

The Hamilton path uses three more edges in the initial $K_4$.
We therefore choose $t$ and $M$ so that $W=\ell-3$. Put $m=(\ell^2/200)^{1/3}$.
Form groups I and III first at scale $m$, starting III at $p=m$,
and let $W_0=O(m\log m)$ be their total path weight. Set
\[
 t=\left\lfloor\frac{\ell-3-W_0}{5m-\sqrt{2m}-2}\right\rfloor
   =\frac{\ell}{5m}+O(\log m).
\]
Scale all weights of groups I and III by $M/m$, retaining their
numbers of indices. Choose $M\ge m$ to satisfy
\[
 (M/m)W_0+t(5M-\sqrt{2M}-2)=\ell-3 .
\]
Here $t=\Theta(\sqrt m)$ since $\ell=10\sqrt2\,m^{3/2}$.
At $M=m$ the left-hand side falls short of $\ell-3$ by less
than $5m$. Its derivative is $W_0/m+t(5-1/\sqrt{2M})\ge4t$
for $M\ge m$. Thus the equation has a unique solution
$m\le M<m+5m/(4t)=m+O(\sqrt m)$.

In the scaled groups I and III the rules of \eqref{table} are
unchanged by homogeneity, except that the initial $p$ and the two
stopping thresholds are now $M/m\le2$. The last $b$ in I is at
least $M-2$, so the allowance at the first step of II in
Lemma~\ref{bound} is now at most $J+2$. The first $b$ in I and the
last $b$ in III are still bounded. Hence the endpoint estimates
change by only $O(1)$, and the telescoping sums still give
\eqref{cost}.

Replace each of the $4k$ numbers $a,b,b,d$ by its ceiling or by four,
whichever is larger. The excess of their sum over $\ell-3$ is an
integer at most $16k$. Subtract this excess from one rounded $a$
in II. The result is still at least four since $a=2M-J$ there and
$k=t+O(\log M)=O(\sqrt M)$.

Split each resulting value of $a$ into integers $r,s\ge2$. At an
unadjusted step take $r=\max\{2,\lceil e\rceil\}$, reducing it if
necessary to leave $s\ge2$. Since $a=e+f$ before rounding and
$1\le e\le f\le2e$, we have $e-1\le r\le e+2$ and
$f-1\le s\le f+2$. Thus $s\le2r+4\le3r+3$ and $r\le s+3$.
At the adjusted step take $r=\lceil M-J\rceil$ and let $s$ be
the remainder. Both are $M+O(\sqrt M)$, so Lemma~\ref{parts}(2)
applies here too. Notice that $r\le e+2$ and $s\le f+2$ still
hold: the adjustment only decreases $s$.

At each step identify the ordered triple $(x,y,h)$ of $A(r,s)$
with $(u,v,U)$, and those of three copies of $B$ with
$(v,w,z),(z,w,v),(z,U,v)$, respectively. The orders of the last
three copies are the rounded values of $b,b,d$ plus two. Keep
the original edges, and take all new vertices distinct. The graph
$G$ is $3$-connected: after any two deletions the original graph
and each attachment are connected and each attachment still meets
the original graph. Replace $uv,vw,wz,zU$ on the Hamilton path by
the spanning paths from Lemma~\ref{parts}, reversing the third one.
Each replacement uses all new vertices of its attachment and no
other original vertex. Thus the resulting path spans $G$ and has
length $(\ell-3)+3=\ell$.

Consider a cycle containing at least three original vertices. Between
successive original vertices the cycle either uses their edge or
runs in a single attachment, avoiding the third vertex of its triangle.
The original vertices are distinct and consecutive ones are adjacent,
so they give a cycle in the weighted graph.

For an attachment $A(r,s)$ the three possible pairs $uv,uU,vU$
give lengths at most $r+s,r+5,s+5$, respectively. These exceed the
corresponding weights $a,e,f$ by at most an absolute constant, even
at the adjusted step. In the copies of $B$ the two pairs other than
$vz$ are, respectively, $vw,wz$; $zw,wv$; and $zU,Uv$. Their
lengths are at most the order of the copy minus two, so the same
conclusion holds since $f\ge d$. For $vz$, Lemma~\ref{parts}(1)
gives at most $\sqrt{2\lceil M\rceil}+2=J+O(1)$ in II. In I and
III we allow an extra $O(\sqrt M)$ per index. There are only
$O(\log M)$ such indices, and at each the projected cycle can use
the edge $vz$ at most once. A cycle containing at most two original
vertices meets the interiors of at most two attachments and has
length $O(M)$, which is smaller than $2\ell/5$ for large $\ell$.

The projected cycle has at most $4k+4$ edges, so the $O(1)$ errors
sum to $O(k)$. By Lemma~\ref{bound} and \eqref{cost},
\begin{align*}
 c(G)&\le\frac25\ell+\frac45M+\frac25t\sqrt{2M}
                  +O(\sqrt M\log M)\\
     &=\frac25\ell+\frac45m+\frac{2\sqrt2\,\ell}{25\sqrt m}
                  +O(\sqrt m\log m).
\end{align*}
Here $\sqrt M=\sqrt m+O(1)$, so the error in replacing
$t\sqrt{2M}$ by $\ell\sqrt{2m}/(5m)$ is $O(\sqrt m\log m)$.
Since $\ell=10\sqrt2\,m^{3/2}$, the two secondary terms sum
to $12m/5$.
\end{proof}

We remark that the coefficient of $\ell^{2/3}$ in Theorem~\ref{th}
is best possible for the graphs constructed above. To see this,
start with the path $UuvwV$ at the
first index. At each subsequent index extend the two ends $u,v$
by $uzwV$ and $vU$, respectively. Finally join the ends by an edge
of the initial clique. In expanding this cycle, use the designated
path for $zw$ and use the path of length $s$ from $v$ to the internal
vertex $q$ of $A(r,s)$, followed by $qU$. The two paths have disjoint interiors, since they come from different attachments.
At each index after the first we thus obtain length at least
$b+f-O(1)$, except for a possible loss $O(k)$ at the single
adjusted index. Also $b_1+f_1=O(1)$. Hence
$c(G)\ge\sum_i(b_i+f_i)-O(k)$. The two telescoping sums in \eqref{cost} differ from their upper
bounds by $O(1)$. This proves the assertion.

\section{The lower bound}\label{sec:lower}
In this section, we shall prove Theorem~\ref{lower}. We first
construct ten cycles through the ends of the given path. We then
exchange initial portions of two cycles to bound the lengths of
successive subpaths, first from one end and then from the other.

\subsection{A covering of the given path}\label{cover}
Bondy and Locke~\cite{BL80} introduced the cycle-covering argument
for this problem. Their proof of Theorem~2 in~\cite[pp.~118--120,
Figs.~9 and~10]{BL81} uses ten cycles. We use the terminology of Locke~\cite[Sections~2 and~3]{Locke}. For completeness, we give the
details of the covering needed here. The hypothesis concerns only
the ends of $P$, and we need to prescribe which pairs of routes
occur together in order to make the exchanges in Section~\ref{exchange}.

Let $P$ be as in Theorem~\ref{lower} and order its vertices from
$s$ to $t$. We use two totally disjoint vines on $P$. To justify
this under our local hypothesis, note that the only use of
connectivity in the proof of the Vine Lemma~\cite[Lemma~1,
pp.~112--113]{BL81} is to obtain internally disjoint paths joining
the ends of $P$. We already have three such paths. The proof thus
gives two disjoint vines, and the operations in~\cite[pp.~114--115]{BL81}
make them totally disjoint without using any further connectivity.

We recall the part of the decomposition that we use
\cite[eqs.~(6)--(7), pp.~116 and~118]{BL81}.
Call each path of a vine an \emph{ear}, directed from its earlier
to its later end on $P$. Ears meet only on $P$, and no two ears
start, or end, at the same internal vertex of $P$. The first ear
of each vine starts at $s$ and its last ends at $t$.
The segment from the start of one ear to the end of the preceding
ear in the same vine is called an \emph{arch}. The maximal arches
under inclusion are the \emph{modules} of $P$. The interiors of
the modules are disjoint; consecutive modules may share an end.
Each module consists of a single arch or an arch containing just
one arch of the other vine (Figure~\ref{modules}).

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.96cm,y=.86cm,ear/.style={line width=.8pt,blue!55!black},pt/.style={fill=black,circle,inner sep=1.65pt}]
\begin{scope}
\draw[thick] (0,0)--(5.6,0);
\draw[ear] (0,1.1) .. controls (1.8,1.1) and (3.45,1) .. (4,0);
\draw[ear] (1.6,0) .. controls (2.15,-1) and (3.8,-1.1) .. (5.6,-1.1);
\draw[ear] (0,-1.55)--(5.6,-1.55);
\foreach \x/\s in {1.6/u,4/v}{\node[pt] at (\x,0){};}
\node[above] at (1.6,0){$u$};\node[below] at (4,0){$v$};
\node[left] at (0,1.1){$Q$};\node[right] at (5.6,-1.1){$Q'$};
\node[left] at (0,-1.55){$R$};\node[right] at (5.6,-1.55){$R'$};
\node[left] at (0,0){$P$};\node[right] at (5.6,0){$P$};
\node at (2.8,-2.2){\small One new ear};
\end{scope}
\begin{scope}[xshift=7.6cm]
\draw[thick] (0,0)--(5.6,0);
\draw[ear] (0,1.42) .. controls (2.1,1.42) and (3.95,1.3) .. (4.55,0);
\draw[ear] (0,.77) .. controls (1.5,.77) and (2.7,.76) .. (3.4,0);
\draw[ear] (1.05,0) .. controls (1.65,-1.3) and (3.5,-1.42) .. (5.6,-1.42);
\draw[ear] (2.2,0) .. controls (2.9,-.76) and (4.1,-.77) .. (5.6,-.77);
\foreach \x/\s in {1.05/u,2.2/a,3.4/b,4.55/v}{\node[pt] at (\x,0){};}
\node[above] at (1.05,0){$u$};\node[above] at (2.2,0){$a$};
\node[below] at (3.4,0){$b$};\node[below] at (4.55,0){$v$};
\node[left] at (0,1.42){$Q$};\node[right] at (5.6,-1.42){$Q'$};
\node[left] at (0,.77){$R$};\node[right] at (5.6,-.77){$R'$};
\node[left] at (0,0){$P$};\node[right] at (5.6,0){$P$};
\node at (2.8,-2.2){\small Two new ears};
\end{scope}
\end{tikzpicture}
\caption{The two possible modules. In the first, $R'=R$. In the second, the new ears start at $u,a$ and the old ears end at $b,v$, in this order.}
\label{modules}
\end{figure}

Let $P[u,v]$ be a module. Write $Q$ for the ear ending at $v$ and
$Q'$ for its successor, starting at $u$. If there is no inner arch,
the other vine has a single ear $R=R'$ passing over the module.
Otherwise let $P[a,b]$ be the inner arch, where $u<a<b<v$.
Then the other vine has an ear $R$ ending at $b$ and its successor
$R'$ starting at $a$. We call the segments between successive
modules and the initial and final segments \emph{gaps}. A gap
between modules may have length zero. If there is no module, $P$
itself is the only gap. See Figure~\ref{vinesfig}.
\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[inkblue!8] (1.97,-.31) rectangle (5.03,.31);
\fill[inkblue!8] (6.97,-.31) rectangle (9.03,.31);
\draw[base] (0,0)--(12,0);
\foreach \x/\y in {0/5,2/9,7/12}
 \draw[heavy,over] (\x,0) .. controls (\x+.9,1.55) and (\y-.9,1.55) .. (\y,0);
\foreach \x/\y in {0/4,3/12}
 \draw[second,over] (\x,0) .. controls (\x+.8,-1.6) and (\y-.8,-1.6) .. (\y,0);
\foreach \x in {1,6,10,11}\fill[black!65] (\x,0) circle (1pt);
\foreach \x/\l in {0/s,2/u,3/a,4/b,5/v,7/{u'},9/{v'},12/t}
 \node[dot] at (\x,0) {};
\foreach \x/\l in {2/u,5/v,7/{u'},9/{v'}}
 \node[below,inner sep=1.6pt] at (\x,-.025){$\l$};
\foreach \x/\l in {3/a,4/b} \node[above,inner sep=1.6pt] at (\x,.025){$\l$};
\node[left] at (0,0){$s$};\node[right] at (12,0){$t$};
\node[above] at (6,1.18){$(s,v),\quad (u,v'),\quad(u',t)$};
\node[below] at (6,-1.2){$(s,b),\quad(a,t)$};
\end{tikzpicture}
\caption{Two vines on $P$, drawn above and below the path.
The labels list the ends of the ears. Two ears start in
$P[u,v]$ and one in $P[u',v']$. The shaded intervals are the
modules. Crossings without dots are not vertices.}\label{vinesfig}
\end{figure}

\begin{lemma}\label{ten}
There are ten cycles through $s$ and $t$, counted with multiplicity,
which together use each edge of $P$ in a module four times, each
edge of a gap eight times and each ear six times. In a module
with two new ears, among the cycles leaving along $P,Q'$ there
is one using no edge of $P[u,v]$, one using exactly $P[b,v]$ there
and one using exactly $P[u,b]$ there.
\end{lemma}
\begin{proof}
If there is no module, use each of the two ears with $P$ four times and the two ears together twice. Suppose now that there is a module.

We construct each cycle as the union of two internally disjoint $(s,t)$-paths. At each gap the available choices are the gap itself and the two ears spanning it. We use each pair consisting of $P$ and one ear four times, and the pair of ears twice.

Consider a module as in Figure~\ref{modules}. The tables give the number of cycles for each incoming pair (row) and outgoing pair (column). A blank means zero.
\[
\begin{array}{c|ccc}
\multicolumn{4}{c}{\text{One new ear}}\\[2pt]
 & P,Q'&P,R'&Q',R'\\ \hline
 P,Q&4&&\\
 P,R&&3&1\\
 Q,R&&1&1
\end{array}
\qquad\qquad
\begin{array}{c|ccc}
\multicolumn{4}{c}{\text{Two new ears}}\\[2pt]
 &P,Q'&P,R'&Q',R'\\ \hline
 P,Q&2&1&1\\
 P,R&1&2&1\\
 Q,R&1&1&
\end{array}
\]

For one new ear we use the five routes $R_1,\dots,R_5$ of Bondy
and Locke~\cite[Fig.~9, p.~119]{BL81} with their multiplicities.
In particular, the middle entry uses $P[u,v]$ forwards three times,
and the bottom right entry uses it backwards once. The other three nonzero
entries use no edge of this segment.

For two new ears we modify the multiplicities and allow the additional
routes shown in the second table. The incoming paths $P,Q,R$ meet
the module at $u,v,b$, respectively, and the outgoing paths $P,Q',R'$
leave at $v,u,a$. For each nonzero entry join the earlier incoming
vertex to the earlier outgoing vertex along $P$, and likewise for
the later vertices. A path from a vertex to itself is trivial.
The two segments are disjoint: for the two incoming pairs containing
$P$ the earlier segment is either the single vertex $u$ or $P[u,a]$.
In the former case the other segment lies in $P[a,v]$; in the latter
it lies in $P[b,v]$.
For the last row one segment is the vertex $v$ and the other is
$P[b,u]$ or $P[b,a]$. Reading the rows in order, the multiplicities on the three segments
$P[u,a],P[a,b],P[b,v]$ are $(1,1,1)$, $(2,1,2)$ and $(1,2,1)$.
Adding gives four on each segment.
Figure~\ref{routes} shows the three entries in the first column of the second table.
\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \k in {0,4.85,9.7}{
\begin{scope}[xshift=\k cm]
\draw[base,densely dotted] (0,0)--(3,0);
\draw[heavy] (0,0) .. controls (.35,-.95) and (2.35,-.97) .. (3.45,-.97) node[right]{$Q'$};
\draw[second] (3,0)--(3.45,0) node[right]{$P$};
\ifdim\k pt<1pt
 \draw[heavy] (-.45,0) node[left]{$P$}--(0,0);
 \draw[second] (-.45,1.05) node[left]{$Q$} ..controls (1,1.05) and (2.7,.98)..(3,0);
 \node at (1.5,-1.5){(a) $0$};
\else
 \ifdim\k pt<7pt
  \draw[heavy] (-.45,0) node[left]{$P$}--(0,0);
  \draw[second] (-.45,.85) node[left]{$R$} ..controls (.75,.85) and (1.78,.78)..(2,0)--(3,0);
  \node at (1.5,-1.5){(b) $P[b,v]$};
 \else
  \draw[second] (-.45,1.25) node[left]{$Q$} ..controls (1,1.25) and (2.7,1.1)..(3,0);
  \draw[heavy] (-.45,.62) node[left]{$R$} ..controls (1,.62) and (1.72,.48)..(2,0)--(0,0);
  \node at (1.5,-1.5){(c) $P[b,u]$};
 \fi
\fi
\foreach \x/\l in {0/u,1/a,2/b,3/v}
 \node[dot] at (\x,0){};
\node[above] at (0,0){$u$};
\foreach \x/\l in {1/a,2/b,3/v}
 \node[below,inner sep=2pt] at (\x,-.015){$\l$};
\end{scope}}
\end{tikzpicture}
\caption{The three ways of leaving a module with two new ears along
$P,Q'$. The dotted parts of $P$ are omitted. In (c) the path entering
along $R$ runs from $b$ back to $u$.}\label{routes}
\end{figure}

The row and column sums of both tables are $4,4,2$. Match
the ten outgoing pairs at each module with the ten incoming pairs
at the next, identifying each ear by the path it represents, even
if its name changes. A pair containing $P$ is continued along the
gap, and a common ear is traversed only once. Suppose the modules share an end. For a pair containing $P$,
one path continues through that vertex. For the pair of ears, just
one occurrence in the last column uses $v$ (it enters along $Q$),
and just one in the last row for the next module uses its initial vertex (it leaves along its first new ear). Match each occurrence
using the common vertex to the one avoiding it.

Thus each choice gives two paths from $s$ which are disjoint
apart from $s$ until they reach $t$.
Joining their ends at $s$ and $t$ gives a single cycle for each
of the ten choices. Each gap edge occurs $4+4=8$ times. Each ear
occurs $4+2=6$ times, counted at the first gap it spans.
\end{proof}

By averaging, some cycle through $s,t$ contains at least $2\ell/5$
edges of $P$. This assertion about the number of common edges
also holds for multigraphs. Delete the loops and subdivide each edge outside $P$ once, using a different new vertex for each edge. The resulting simple graph still contains three internally disjoint $(s,t)$-paths. Suppressing the subdivision vertices on the cycle preserves all its edges in $P$. For $\ell=1,2$ one of the three paths is distinct from $P$ and internally disjoint from it, and closes $P$ to a cycle.

\subsection{Exchanging parts of two cycles}\label{exchange}
We shall apply Lemma~\ref{ten} to bound the length of a longest
cycle through $s$ and $t$ from below.

\begin{proof}[Proof of Theorem~\ref{lower}]\solid
Let $c$ be the maximum length of a cycle through $s$ and $t$.
Suppose $r$ ears start at internal vertices of $P$. Since two more
start at $s$, the ears have total length $r+2+e$, where $e$ counts
their internal vertices. Let $g$ be the total length of the gaps.

By Lemma~\ref{ten}, the ten cycles $C_1,\ldots,C_{10}$ have total
length $4(\ell-g)+8g+6(r+2+e)$. Thus
\begin{equation}\label{deficit}
 10c-4\ell=6(r+2)+4g+6e+d,\qquad
 d=\sum_{i=1}^{10}\bigl(c-m(C_i)\bigr).
\end{equation}
The initial and final gaps each have length at least one if there
is a module. Otherwise $g=\ell$. In either case $g\ge2$ and $d\ge0$,
so $c\ge 2\ell/5+2$.

Consider two cycles leaving the same module $P[u,v]$ along $P$
and the same ear ending at $y$. Count the entire ear in the initial
part of each cycle. This part consists of two paths from $s$, one
to $v$ and one to $y$; the remaining paths join $v,y$ to $t$.
Except for the chosen ear, the initial part uses only $P[s,v]$
and ears already ending there. The remaining part uses only
$P[v,t]$ and ears starting there. Distinct ears have disjoint
interiors and miss $P$ internally. Consequently either initial
part meets either remaining part only at $v$ and $y$. If the next
module starts at $v$, both cycles continue through that vertex
along the branch corresponding to $P$. If $y=t$, the remaining
path from $y$ is trivial. Thus interchanging the two initial parts
still gives cycles through $s,t$.

As $c-m(C_i)\le d$ for every $i$, the lengths of the two initial
parts differ by at most $d$. Otherwise replacing the shorter one
by the longer one gives a cycle through $s,t$ of length greater
than $c$.

For a module with one new ear, the two nonzero entries in column
$P,R'$ use all or none of $P[u,v]$. For a module with two new ears,
the three entries in column $P,Q'$ use no edge of $P[u,v]$, the
segment $P[b,v]$, or the segment $P[u,b]$, respectively
(Figure~\ref{routes}). Divide each module of the latter kind at $b$.

This gives $r$ subpaths in all. Let $S_j$ be the total length of
the first $j$ from $s$, with $S_0=0$. We claim that
\begin{equation}\label{rec}
 S_j-S_{j-1}\le S_{j-1}+g+e+d+j+1\qquad(1\le j\le r).
\end{equation}
Indeed, compare the cycle using the $j$th subpath with the cycle
using no edge of its module in the same column of the table.
Count each ear when it starts. The same new ears occur in both
initial parts, so their lengths cancel. The first cycle gains
$S_j-S_{j-1}$ on the module. Hence this gain is at most $d$
plus the length of the second cycle before the module. At most
$j-1$ ears have started internally before this module, since a
module contributes as many subpaths as it has new ears. Thus the
second cycle has used at most
$S_{j-1}+g$ edges of $P$ and at most $j+1$ ears, including at most
two starting at $s$. These ears have total length at most $j+1+e$.
The bound on the difference of the initial lengths gives \eqref{rec}.

Put $A=g+e+d+3$. Adding $j+A$ to the bound for $S_j$ in
\eqref{rec} gives $S_j+j+A\le2(S_{j-1}+j-1+A)$. Since $S_0=0$,
induction yields $S_j\le(2^j-1)A-j$.

Reverse $P$ and the two vines and apply Lemma~\ref{ten} again.
This reverses the order of the modules without changing $r,g,e$.
The new cycles need not be the old ones, but their total length
is unchanged by the multiplicity count, so $d$ is unchanged too. In a module with two new ears the division is now at $a$ instead of $b$. Thus the first $\lfloor r/2\rfloor$ subpaths from $s$ and the first $\lceil r/2\rceil$ from $t$ together cover all the modules. If the two lists meet inside a module, they overlap on $P[a,b]$.

Adding the gaps, we obtain
\[
 \ell\le g-r+A\bigl(2^{\lfloor r/2\rfloor}+2^{\lceil r/2\rceil}-2\bigr)
 \le \frac{3}{\sqrt2} A\,2^{r/2}.
\]
Here $g\le A$ and the sum of the two powers of two equals
$2^{r/2}$ times $2$ or $3/\sqrt2$ according as $r$ is even or odd.
Also \eqref{deficit} gives $10c-4\ell-6r-A=9+3g+5e\ge15$.
Consequently
\[
 \ell\,2^{-(10c-4\ell)/12}
 \le \frac{3}{\sqrt2} A\,2^{-(A+15)/12}<6,
\]
since the maximum of the middle expression, attained at
$A=12/\ln 2$, is $36/(\sqrt2\,2^{5/4}\mathrm e\ln 2)<6$.
Taking logarithms to base two gives $c\ge 2\ell/5+\frac65\log_2(\ell/6)$.
\end{proof}

\section*{Declaration on the use of generative AI}
The author chose the problem, directed the research and guided
the development and revision of the proofs. ChatGPT assisted in exploring constructions, developing
and checking arguments, and editing the manuscript. All seven figures were drawn with the assistance of ChatGPT using TikZ.
The author takes full responsibility for the contents of the paper.

\end{document}